%% file: padded-rulers.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\PG}{\operatorname{PG}}
\title{Exact thresholds for high-multiplicity Golomb rulers}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a ruler with \(g+b\) integer marks on which each positive distance occurs at most
\(g\) times, the least possible diameter is bounded below by \(g+2b-2\).
We determine the first multiplicity attaining this bound for every \(b\):
for \(b\ge2\) it is the sum of the \(b\) cheapest gap lengths, with \(d-1\)
copies of length \(d\ge2\), minus \(2b\). One step below the threshold,
the optimum diameter stays the same for every \(b\ge3\). The proof uses
cyclic cuts of Williams's gap schedules, her quantitative distance bounds,
and finite exact certificates. An interior position avoiding short
midpoints supplies the second ruler at every sufficiently large size.
Both parts are kernel-checked in Lean for every \(b\ge1\), with no
hypotheses: explicit certificates for \(b\le496\), and for larger \(b\) the
construction, the deletion step and a direct bound on every distance count of
the literal cut word.
\end{abstract}

\section{Two extremal questions}
For \(A\subset\{0,\ldots,M\}\) containing both endpoints, put
\(r_A(d)=|\{x\in A:x+d\in A\}|\).
Write \(G(g,n)\) for the minimum diameter of an \(n\)-mark ruler satisfying
\(r_A(d)\le g\) for all positive \(d\). Gupta and O'Bryant~\cite{go} ask for the
least \(g=g_0(b)\) with \(G(g,g+b)=g+2b-2\), and for the optimum one step below.
Akwei~\cite{akwei} reports thresholds through \(b=31\) and answers the second
question through \(b=12\), and conjectures that the padded greedy bound is
always attained (Conjecture~6 of~\cite{akwei}). The OEIS records the conjectured threshold as
A006463 for \(b\ge2\)~\cite{oeis}.

Let \(B(b)\) be the sum of the \(b\) smallest entries of the multiset in which
each integer \(d\ge2\) occurs \(d-1\) times. Set \(g_b=B(b)-2b\) and
\(M_b=B(b)-2\).
\begin{theorem}\label{thm}
One has \(g_0(1)=1\) and \(g_0(b)=g_b\) for every \(b\ge2\).
For every \(b\ge3\), \(G(g_b-1,g_b-1+b)=M_b\).
\end{theorem}
In closed form, for \(\binom{k-1}{2}<b\le\binom{k}{2}\), \(b\ge2\),
\[
  g_0(b)=2\binom{k-1}{3}+(k-2)\bigl(b-\tbinom{k-1}{2}\bigr).
\]
Indeed \(g_b\) sums the cheapest lengths after subtracting two from each.
In particular \(g_0(32)=140\). With 172 marks and a cap of 140 the optimum
diameter is 202. With 171 marks and a cap of 139 the optimum is still 202.
At \(b=512\) the two caps are 10416 and 10415 and the shared optimum is 11438.

\section{Lower bounds}
With \(g+b\) marks there are \(M+1-g-b\) holes. Each hole removes at most
two of the \(M\) unit edges, so \(g\ge r_A(1)\ge2(g+b)-M-2\).
Thus \(M\ge g+2b-2\).

\begin{lemma}\label{lower}
At equality in the unit-edge bound, \(M+2\ge B(b)\) for \(b\ge2\).
\end{lemma}
\begin{proof}
There are \(b-1\) holes \(H\). For \(1\le d\le M\), inclusion--exclusion gives
\[
 r_A(d)=g+1-d+r_H(d)+E(d),\qquad
 E(d)=|\{h\in H:h<d\}|+|\{h\in H:h>M-d\}|.
\]
Indeed the two terms in \(E\) count the missing incidences at the ends when
one subtracts two incidences per hole. Hence \(r_H(d)+E(d)\le d-1\).
Write \(u,v\) for the distances from the endpoints to the nearest holes.
Take the consecutive gaps between holes and append \(u+1,v+1\).
An interior gap equal to \(d\) uses one term of \(r_H(d)\); an appended length
equal to \(d\) uses one term of \(E(d)\), with the ends counted separately.
All these lengths are between 1 and \(M\), and the budget at 1 excludes length 1.
Thus \(b\) lengths of total \(M+2\) fit the capacities \(d-1\).
Choosing the cheapest entries proves the claim.
\end{proof}

This argument also evaluates Akwei's padded greedy bound \(\PG(b-1)\).
That relaxation retains only the counts of consecutive interior gaps of length
\(d\), with capacity \(d-1-[u<d]-[v<d]\) and admissible positive ends
\((u,v)\ne(1,1)\). The argument with the two appended lengths shows
\(\PG(b-1)\ge B(b)-2\). Conversely, for \(b\ge4\) take the \(b\) cheapest
lengths, use their two largest entries minus one as the ends, and keep the
rest as interior gaps. If the largest entry is \(k\), the selected pair is
\((k,k)\) or \((k-1,k)\). In the first case the interior capacity at \(k\)
loses two slots, both already removed. In the second case the capacity at
\(k-1\) loses one slot, already removed, and no \(k\) remains inside.
All smaller capacities are unchanged and all larger capacities are
nonnegative. The ends are admissible. Consequently \(\PG(b-1)=B(b)-2\)
for all \(b\ge4\). Ordering the gaps to meet the full distance constraints
is the additional requirement in Theorem~\ref{thm}.

\section{Explicit certificates for the base cases}
Use the first \(b\) gaps of Williams's even or odd AW schedule~\cite{aw}
at the least \(k\) with \(k(k-1)/2\ge b\). Try cyclic cuts of this list.
For rotated gaps \(s_1,\ldots,s_b\), place the holes at
\(s_1+\cdots+s_i-1\) for \(1\le i<b\). The certificate gives the cut,
every hole and an interior mark \(x\) to delete. A deletion suffices if
\(x\) belongs to a pair at every distance occurring \(g_b\) times:
deletion then lowers every saturated count. Intersecting the sets of
eligible marks finds such an \(x\) directly.

For each \(4\le b\le512\), the standalone checker forms the complement of
the listed holes, counts its marks, and tests both rulers at every positive
distance up to their diameter. With bit \(i\) denoting membership of \(i\),
the number of set bits in \(A\mathbin{\&}(A\mathbin{\gg}d)\) is exactly
\(r_A(d)\). It also independently sums the \(b\) cheapest lengths.
These 509 pairs of witnesses establish both upper bounds on the tabulated
interval. They include every base case needed in the uniform argument below.

\input{uniform}

\paragraph{Verification and scope.}
An independent implementation generated the full-word coordinates directly
from the four progressions in each row. Counting by index difference verified
26,724,200 full-word distance cases and 5,504 direct prefix-distance cases
in the finite part. A separate symbolic enumeration from row coordinates
matched all of Williams's middle-range event records, including their
multiplicities. It checks affine coefficients by vanishing second differences:
for each fixed phase the coordinate expressions have total degree at most two.
Both implementations and replay instructions accompany the paper.

\paragraph{Formal status.}
The Lean development (Lean 4.36, core library only) encodes a ruler as a
Boolean word whose first and last entries are marks. \texttt{Sets.lean}
proves this equivalent to the definition in~\cite{go}, where a ruler is a
finite set of integers, \(r(d)\) counts ordered pairs \((a,b)\) with
\(b-a=d\), and the diameter is \(\max-\min\) (theorem \texttt{GEq\_iff}).
The theorems below are also stated in that form
(\texttt{problem4\_sets\_upTo496}, \texttt{problem4\_sets}). \texttt{Problem4.lean} states both parts literally:
\(G(g_0,g_0+b)=g_0+2b-2\) with \(g_0\) least among positive caps, and, for
\(b\ge3\), \(G(g_0-1,g_0-1+b)=g_0+2b-2\). Every theorem below reports only the
axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\begin{itemize}
\item \texttt{problem4\_upTo496}: both parts for every \(1\le b\le496\),
unconditionally. The universal lower bounds hold for arbitrary words; the
upper bounds are the 493 explicit witness pairs for \(4\le b\le496\), each
checked by the kernel, together with \(b\le3\).
\item \texttt{uniformAt}: for every \(b\ge497\), the literal rotated prefix of
the AW schedule (the three cuts of the preceding section) has the required length,
number of marks, endpoints, number of holes, total span and two-gap spacing,
and its gap multiset is the \(b\) cheapest lengths. The midpoint deletion
then yields both optima from two distance inequalities.
\item \texttt{shortBound}: the first inequality, Lemma~\ref{short}
(\(Q(d)\le d-1\) for \(d\le3h\)), is proved for the literal word at every
\(h\ge16\) and every \(t\). The proof does not use Williams's estimates: any
three consecutive gaps exceed \(3h\), and each row contributes at most two
adjacent pairs with a given sum (for even \(k\) the top row value occurs three
times but no lower row reaches it), giving at most \(2h-2\) or \(2h\) pairs.
\item \texttt{highBand}: the middle-range inequality \(Q(d)\le d-2\) for
\(b+2k\le d\le2b\). Hole pairs and holes near the right end have disjoint left
endpoints, so \(Q(d)\le b-1+\#\{\text{holes}<d\}\), and two-gap packing bounds
the last term by \(2k-2\).
\item \texttt{midBound} (\texttt{MidProof.lean}): the remaining inequality
\texttt{MidBound}: for every \(h\ge16\), \(\eta\in\{0,1\}\), \(1\le t\le k-1\)
and \(3h<d<b+2k\), the literal word \(w\) obtained from the cut prefix satisfies
\(\mathrm{burden}(w,d)+1<d\), i.e.\ \(Q(d)\le d-2\).
\item \texttt{problem4}, \texttt{problem4\_sets}: both parts for every
\(b\ge1\), with no hypotheses.
\item \texttt{g0\_closed}, \texttt{problem4\_sets\_closed}: the threshold in
the Lean statement equals the closed form of Section~1,
\(2\binom{k-1}{3}+(k-2)\bigl(b-\binom{k-1}{2}\bigr)\) for
\(\binom{k-1}{2}<b\le\binom{k}{2}\), \(b\ge2\), and the main theorem holds
with that expression written out.
\item \texttt{part2\_small}: for \(b\le2\) one has \(g_0(b)-1=0\), outside the
problem, since caps are positive. If \(g=0\) were admitted, \(G(0,1)=0\ne
g_0(1)+2\cdot1-2\), and no \(0\)-ruler has two marks.
\end{itemize}
The Lean proof of \texttt{MidBound} does not use Williams's estimates or
\texttt{finite.cpp}; it bounds the literal word directly.
\begin{enumerate}
\item \emph{Cut transfer.} For \(t\ge2\) the holes of the cut word are the rows
part \(Y\) followed by \(t-2\) terminal marks, so \(\mathrm{burden}(w,d)\) is at
most the pair count of \(Y\) plus counts near the two ends and the terminal
marks (\texttt{burden\_t2}); none of these depends on \(t\). For \(t=1\) the
odd cut moves the top row behind the terminal gap; the crossing pairs lie in
one window of width \(d-k\), and two-gap spacing bounds them and both ends
(\texttt{burden\_t1}). One allowance \texttt{bnd} covers both cases.
\item \emph{Row families.} Each row of \(Y\) consists of four arithmetic
progressions with steps \(4h+c+2r\), \(c\in\{3,4,5\}\). Pairs at distance
\(d\) inside a row, or between consecutive rows, are sorted by phase pair and
by index lag. A family whose two steps differ by one meets the distance in an
interval of rows; a family with equal steps pins a single row; jumps over a
whole row start in the first few rows (\texttt{rowsPair\_le\_famO/E}).
\item \emph{Bands, \(h\ge60\), \(3h<d<264h\).} A generator
(\texttt{gen/generate\_bands.py}) covers \(d/h\in[3,264]\) by 65 bands for each
parity and adds the lines \(d=2k\) (both parities) and \(d=3k\) (even), where the
term for \(k\mid d\) is large. In each band it bounds every family by a linear
function of \((h,d)\) with rational coefficients; the kernel checks each bound
from the family lemmas and then checks the linear sum against \(d\). There are
about 22{,}000 such bounds.
\item \emph{Large distances, \(d\ge264h\).} With \(Q=\lfloor d/12h\rfloor\ge22\)
every label is symbolic: a row has at most one lag per unequal-step phase pair
and per pair into the next row, an equal-step family contributes at most
\(h-\ell\) at lag \(\ell\), and the resulting quadratic inequality in \(Q\) and
\(h\) holds (\texttt{crudeO}, \texttt{crudeE}).
\item \emph{Heights \(16\le h\le59\).} The kernel evaluates the exact pair
counts of \(Y\) at every distance from one product of two packed integers,
\(\sum_y 2^{wy}\cdot\sum_y 2^{w(W-y)}\), and checks both allowances
(\texttt{smallCheck}, \texttt{pairCount\_eq}). The worst margin is \(3\), at
\(h=16\), \(d=2k\).
\end{enumerate}
\texttt{build.sh} regenerates every certificate, compares the generated
assembly with the committed one, compiles all modules and audits the axioms of
the final theorems. As a separate sanity check,
\texttt{check\_residual.py} evaluates \texttt{MiddleBound} in its exact Lean
form for every \(t\) at
\(16\le h\le40\) and for sampled \(t\) at \(h=50,64,80,100\). The written,
computer-assisted argument above, through Williams's estimates and
\texttt{finite.cpp}, is independent of the Lean proof and awaits independent
review.

\paragraph{Contributions.}
OpenAI Codex assisted with literature search, mathematics, code and drafting.
Anthropic's Claude (Claude Code) independently audited the argument against the
original problem, and wrote the Lean proof of Lemma~\ref{short}, the Lean
assembly of the main theorem and the Lean proof of \texttt{MidBound} (row
families, band certificates and their generator, the large-distance bound and
the kernel checks for \(16\le h\le59\)).

\end{document}

%% file: uniform.tex
\section{A cut for every size}
Let \(k\) be the least integer with \(b\le\binom{k}{2}\), write
\(k=2h+1+\eta\), \(\eta\in\{0,1\}\), and put \(t=b-\binom{k-1}{2}\).
Then \(1\le t\le k-1\). Use Williams's full word at cutoff \(k\)
\cite[Section 2]{aw}, retaining its entire row part and exactly \(t\) of its
terminal \(k\)'s. This prefix contains the \(b\) cheapest gaps. View it on a
circle, with the join from the last \(k\) to the first gap called the seam.
For \(h\ge16\) cut as follows.
\begin{itemize}
\item If \(t\ge2\), cut just before the final \(k\), between two \(k\)'s.
\item If \(t=1\) and \(k\) is even, cut at the seam.
\item If \(t=1\) and \(k\) is odd, cut between the last guard and the last
fourth gap of the first row. Both lengths are \(k-1\).
\end{itemize}
If \(s_1,\ldots,s_b\) is the resulting list, set \(M=B(b)-2\) and place
holes at \(s_1+\cdots+s_i-1\), \(1\le i<b\). Write \(Q(d)=r_H(d)+E(d)\)
and \(r_*(d)\) for the distance count on the uncut, unshortened full AW word,
including both endpoints. Put \(N=1+\binom{k}{2}\), its number of marks.

\begin{lemma}\label{short}
For \(h\ge16\) and \(1\le d\le3h\), \(Q(d)\le d-1\).
\end{lemma}
\begin{proof}
Consecutive gap pairs have sum at least \(k+1\) by Williams's Lemma 3;
this also holds across the seam since the gap before it is \(k\).
For \(d\le k\), only single gaps can supply a hole pair. On either end
only the nearest hole can contribute. If \(c_d\) is the total number
of gaps of size \(d\), then
\[
 Q(d)=c_d+[s_1<d]+[s_b<d].
\]
Indeed an end gap equal to \(d\) is lost from the interior count but its
nearest hole is at distance \(d-1\). Both end gaps are at least \(k-1\).
Only \(d=k\) needs attention: either both ends equal \(k\), or \(t=1\)
and \(Q(k)\le1+2\le k-1\).

Now take \(k<d\le3h\). A run using gaps on both sides of the seam has
sum at least \(k+h+1>3h\). All hole pairs therefore inject into the
pairs counted by \(r_*(d)\). The explicit two-gap count in the proof of
Williams's Lemma 3 gives \(r_*(d)\le2h-2\) for odd \(k\) and
\(r_*(d)\le2h\) for even \(k\).
For the first cut, the first two gaps inward at either end have sum
at least \(k+h+1\): next to the terminal run the row gaps are at least
\(h+1\). The even seam cut has the same property with \(k-1\) at the
first end. In both cases \(E(d)\le2\). For the odd first-row cut,
one side begins \(k-1,2,k-1\) and the other \(k-1,h+1\), so \(E(d)\le3\).
The odd total is at most \(2h+1\le d-1\), and the even total at most
\(2h+2\le d-1\).
\end{proof}

The Lean module \texttt{Short.lean} proves this lemma for the literal
cut word at every \(h\ge16\) and every \(t\) (theorem \texttt{shortBound}).

\begin{lemma}\label{cut}
At every \(1\le d\le2b\) and \(h\ge16\),
\(Q(d)\le r_*(d)+3(\lfloor d/h\rfloor+2)\).
\end{lemma}
\begin{proof}
In an interval of length \(d\), successive circular prefix marks have
at most \(2\lfloor d/(k+1)\rfloor+2\le\lfloor d/h\rfloor+2\)
representatives: pair consecutive gaps disjointly. The circumference
is larger than \(2b\), since all gaps are at least two and some exceed two.
A hole pair is a run of consecutive interior gaps. A run that does
not cross the seam occurs at its own starting position in the full word.
Every remaining run starts within \(d\) of the seam on the preceding
side, with at most one match per start. Each of the two boundary counts
in \(E(d)\) is bounded by the same interval estimate. These are the
three charges in the inequality.
\end{proof}

\section{Uniform control above the short distances}
We prove \(Q(d)+3\le d-1\) for \(3h<d\le2b\) at \(h\ge16\).
For \(16\le h\le215\), the accompanying \texttt{finite.cpp} checks the
two full words at each height. It enumerates exactly their pairs up to
distance \(2\binom{k}{2}\). If the bound in Lemma~\ref{cut} plus four
exceeds \(d-1\), it instead counts \(Q(d)\) directly for each admissible
\(t\) and tests \(Q(d)+3\le d-1\). Its loops cover both parities, every
terminal count and every required distance. Below we dispense with any
upper bound on \(h\).

\paragraph{The range \(3h<d<200h\), \(h\ge216\).}
We use the quantitative estimates from Appendix B of Williams~\cite{aw}.
For each closed band \(j/8\le d/h\le(j+1)/8\), \(24\le j<1600\),
her recorded upper bound \(U_j\) bounds \(r_*(d)/h\), except on the
three separately listed lines \(d=2k,3k,4k\). For both parities the
exact rational inequalities
\[
 216\bigl(j/8-1/151-U_j\bigr)
 \ \ge\ 3\bigl(\lfloor(j+1)/8\rfloor+2\bigr)+4
\]
are checked in \texttt{uniform.py}. On a listed line \(d=sh+c\),
\(0<c<216\), the analogous check uses \(s\) as the lower bound on
\((d-1)/h\) and as \(\lfloor d/h\rfloor\), and uses its line-specific
upper bound. The least difference of the two sides over the 3,158
checks is \(2/151\). Since \(h\ge216\) and \((d-1)/h\ge j/8-1/151\)
on the ordinary bands, Lemma~\ref{cut} gives the required budget.

\paragraph{The range \(200h\le d\le2b\), \(h\ge216\).}
Write \(H_0=h+1\). Williams's Lemma 4 gives
\(3r_*(d)\le2d+182H_0\) for \(d<N\).
For \(N\le d\le2b<2N\), the following extension of the row count gives
\[
                 3r_*(d)\le2d+278H_0 .
\]
Here are the details of the changed term. In Williams's division into
four progressions per row, the restriction \(d<N\) enters when bounding
matches between two distinct rows. Let \(a<H_0\) index the later row and let \(z\) be the number of rows
strictly between the two. Those intervening rows contain at least \(a\)
complete blocks each, giving \(4H_0az\le d<2N<4H_0^2\), hence \(az<H_0\).
The progression steps \(f,s\) differ by at most \(2z+3\) and are distinct,
so \(q=\gcd(f,s)\le2z+3\). The available index span in the later row obeys
\[
 (a-1)q\le 2az+3a<5H_0<2f,\qquad f\ge4H_0.
\]
Two matches at later indices \(j<j'\) yield a positive coordinate
difference \((j'-j)s\) divisible by both \(f\) and \(s\).
Therefore \(f\le(j'-j)q\). Three matches would consume at least \(2f\)
in scaled index span, a contradiction. Both inequalities are checked in
Lean (\texttt{extendedRowBudget} and \texttt{noThreeMatches}).
The half-open intervals of the rows are disjoint, and translating their
list by \(d\) preserves disjointness. Charge each nonempty intersection
to its left endpoint, which belongs to one of the two lists of interval
starts. Each start identifies at most one intersecting pair; there are
at most \(2H_0\) starts in total. Lean verifies this charging bound
for abstract disjoint row intervals (\texttt{Rows.translatedOverlap});
the interpretation as intervals of the literal schedule is separate.
Each row pair contributes sixteen
progression pairs. Their contribution
therefore rises from \(32H_0\) to \(64H_0\). The other terms in the proof
(exceptional marks, unequal steps within a row, and equal steps within a
row) require no upper bound on \(d\). This gives the displayed estimate.
Now \(3\lfloor d/h\rfloor\le d/72\).
For \(d<N\), \(d\ge200h\) implies \(23d/72\ge200(23/72)h>
182H_0/3+10\). For \(d\ge N\), use \(N\ge2h^2\ge432h\)
to obtain \(23d/72>278H_0/3+10\).
In either case \(r_*(d)+3(\lfloor d/h\rfloor+2)+4<d\).
This proves the required bound, with the integer arithmetic also
checked in Lean.

\section{Dropping the multiplicity by one}
For \(h\ge16\), choose a new hole \(x\) more than \(3h\) from both ends,
away from the existing holes and from every midpoint of two distinct
holes separated by at most \(6h\). Such an integer exists. Each hole has
at most five successors within \(6h\), since six gaps sum to at least
\(3(k+1)>6h\). The exclusions thus cover at most \(6(b-1)+6h+2\)
positions. Pairing gaps gives \(M+1\ge h(b-1)-1\), which is larger:
\(b\ge497\) and \((h-6)(b-1)>6h+3\).

For \(d\le3h\), this deletion increases \(Q(d)\) by at most one: it adds
no boundary incidence and cannot create hole pairs on both sides at distance
\(d\). At any larger distance it adds at most two pairs and two boundary
incidences. The proved margins give \(Q_{\rm new}(d)\le d\) for all
\(d\le2b\); the original ruler has \(Q(d)\le d-1\). By inclusion--exclusion,
\(Q_{\rm new}(d)\le d\) is precisely the test for cap \(g_b-1\) with the
extra hole. For \(d>2b\) the entire interval already has at most
\(\max(0,M+1-d)\le g_b-1\) pairs.

For \(h<16\) the cutoff is at most 32, so \(b\le496\). The explicit
certificates from the preceding section cover \(4\le b\le496\).
For \(b=2\) omit position 1 in \([0,3]\); for \(b=3\) omit \(2,4\) in
\([0,6]\) at cap 2 and \(1,3,4\) at cap 1. At \(b=1\) two adjacent
marks establish \(g_0(1)=1\). This completes the upper constructions.
Lemma~\ref{lower} excludes any earlier threshold. One step below, the
unit-edge bound requires diameter at least \(M_b-1\), and equality there
would contradict Lemma~\ref{lower}. Thus the second optimum is \(M_b\),
completing the proof of Theorem~\ref{thm}.